\documentclass[reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{mathtools,amssymb}
\usepackage[expansion=false]{microtype}
\usepackage[unicode,hidelinks]{hyperref}
\hypersetup{
  pdftitle={Lattice tilings, toric spines, and the dual covering radius},
  pdfauthor={Kachon Ng},
  pdfsubject={Geometry of numbers and geometric measure theory},
  pdfkeywords={high-dimensional-geometry, geometry-of-numbers, lattice-tilings,
    isoperimetric-inequalities, spectral-geometry}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}

\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\HH}{\mathcal H^{n-1}}
\newcommand{\T}{{T_P}}
\newcommand{\K}{\mathcal K}
\newcommand{\lp}{\lambda_{\mathrm{pack}}}
\newcommand{\hp}{\mathfrak h}
\newcommand{\ind}{\mathbf 1}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{\emph{#2}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\DeclareMathOperator{\Per}{Per}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\Vor}{Vor}
\DeclareMathOperator{\interior}{int}

\begin{document}

\title[Lattice tilings and toric spines]{Lattice tilings, toric spines,\\
  and the dual covering radius}
\author{Kachon Ng}
\email{kachonng.wjj@gmail.com}
\date{}

\begin{abstract}
Let \(P\subset\R^n\) be a lattice of covolume \(D\).
Write \(F(P)\) for the least boundary area of a fundamental domain
and \(S(P)\) for the least area of a spine meeting every
noncontractible loop in \(\R^n/P\), both taken as infima.
We prove \(F(P)=2S(P)\asymp D\mu(P^*)\), where \(\mu(P^*)\) is
the covering radius of the dual lattice. This answers Questions~1
and~2 of Kindler, O'Donnell, Rao and Wigderson up to universal factors.
The least Dirichlet energy \(\lp(P)\) of a nonnegative
\(L^2\)-normalized Sobolev function whose positive set packs by
\(P\) satisfies \(\lp(P)\asymp\mu(P^*)^2\).
The sharp bound \(\lp(P)\ge4\pi^2\mu(P^*)^2\) is an equality
exactly when \(P\) has an orthogonal basis.
Let \(I_p(P)\) be the least perimeter divided by \(D\) when each
unit normal is weighted by its \(\ell_p\) norm. For \(1\le p\le2\)
we prove \(\inf_O I_p(OP)\asymp\|b\|_p\) and
\mbox{\(\sup_O I_p(OP)\asymp n^{1/p-1/2}\|b\|_2\)}, where \(O\) ranges
over orthogonal maps and \(b\) lists the reciprocal scales of the
canonical filtration. The constants are uniform in \(P,n,p\).
\end{abstract}

\maketitle
\vspace{-1.4\baselineskip}

\section{Introduction}\label{sec:intro}

How small can the boundary area of a tile be when the translation
lattice is prescribed? Kindler, O'Donnell, Rao and Wigderson
\cite[\S1.2, Questions~1 and~2]{KORW} asked this question and its
counterpart for surfaces that cut every noncontractible loop in
the quotient torus. We give a common answer in terms of the dual
covering radius.

Let \(P\subset\R^n\) be a full lattice, \(n\ge1\), \(D=\det P\) its covolume and
\(\T=\R^n/P\) its flat torus. Write
\[
 P^*=\{\xi\in\R^n:\ip{\xi}{x}\in\Z\text{ for all }x\in P\},
 \qquad \mu(P^*)=\max_{\theta\in\R^n}\dist(\theta,P^*).
\]
A \emph{fundamental domain} is a compact set \(K\) with piecewise
\(C^1\) boundary whose \(P\)-translates cover \(\R^n\) and have pairwise
disjoint interiors. A \emph{spine} is a closed piecewise \(C^1\)
hypersurface in \(\T\) meeting every noncontractible closed curve.
Let \(F(P)\) and \(S(P)\) denote the infima of the boundary area
of a fundamental domain and the area of a spine, respectively.

A measurable set \emph{packs} by \(P\) if its distinct translates
by \(P\) are disjoint up to null sets. Define the packing energy by
\begin{equation}\label{eq:lambda}
 \lp(P)=\inf_{0\le f\in H^1(\R^n)}
 \left\{\|\nabla f\|_{L^2}^2:
  \ \|f\|_{L^2}=1,\
  \{f>0\}\text{ packs by }P\right\}.
\end{equation}

\begin{theorem}[Area and energy]\label{thm:main}
For every full lattice \(P\subset\R^n\),
\begin{equation}\label{eq:main}
 \frac{F(P)}D=\frac{2S(P)}D
   \asymp \sqrt{\lp(P)}\asymp\mu(P^*).
\end{equation}
Restricting the tiles or the spines to be polyhedral leaves the two
infima unchanged.
\end{theorem}

The comparison signs \(\lesssim\) and \(\asymp\) use absolute constants
throughout. Thus \eqref{eq:main} gives the order of magnitude for a
single prescribed lattice, leaving the exact areas open in general.
A typical interface contributes twice to the boundary of a tile and
once to the cut in the torus. Section~\ref{sec:tiles} justifies this
count at the level of infima. Corollary~\ref{cor:arbitrary} even
allows arbitrary sets meeting all noncontractible loops.

For \(P=\Z^n\) we recover the order \(\sqrt n\) of the least
boundary area, since \(\mu(\Z^n)=\sqrt n/2\). The unit cube itself
has area \(2n\). We allow disconnected and nonconvex tiles.
For the problem with a convexity constraint see Naor and Regev
\cite{NR} and Novaga and Song \cite{NS}.

The packing constraint in \eqref{eq:lambda} serves two purposes.
Superlevel sets of admissible functions provide pieces from which
one can build a tile. Disjointness of translates also preserves
energy under periodization with a phase, giving a sharp lower bound.

\begin{theorem}[Sharp lower bound]\label{thm:rigidity}
The infimum in \eqref{eq:lambda} is attained. One has
\[
 \lp(P)\ge4\pi^2\mu(P^*)^2,
\]
with equality if and only if \(P\) has an orthogonal basis. In that
case the minimizer is unique up to translation. It is the positive,
normalized Dirichlet ground state of a fundamental box, extended by
zero.
\end{theorem}

\subsection{Rotating the lattice}
Suppose that the cost of a face depends on its normal. For instance,
the \(\ell_1\) norm of a unit normal ranges from one on a coordinate
axis to \(\sqrt n\) on a diagonal. How much of this variation remains
when the tile is chosen optimally for each orientation of the lattice?
For \(1\le p\le2\) put
\begin{equation}\label{eq:Ip}
 I_p(P)=\inf_K\frac1D\int_{\partial K}\|\nu_K(x)\|_p\,d\HH(x),
\end{equation}
where \(K\) ranges over bounded polyhedral fundamental domains and
\(\nu_K\) is the Euclidean outer unit normal. The coordinate axes used
in the norm stay fixed as \(P\) rotates. In particular \(I_2=F/D\).

Let \(\Delta_i(P)\) be the least covolume of a rank \(i\) sublattice
of \(P\), measured in its span, with \(\Delta_0(P)=1\). Let \(h\)
be the greatest convex function on \([0,n]\) satisfying
\(h(i)\le\log\Delta_i(P)\) at the integers. Define
\begin{equation}\label{eq:scales}
 b_i=\exp\big(h(i-1)-h(i)\big),\qquad 1\le i\le n .
\end{equation}
Thus \(b_1\ge\cdots\ge b_n>0\). For a rectangular lattice of side
lengths \(a_1\le\cdots\le a_n\), one has \(b_i=a_i^{-1}\).

\begin{theorem}[Extremal orientations]\label{thm:rot}
For every \(P\) and \(1\le p\le2\),
\begin{equation}\label{eq:rot}
 \inf_{O\in O(n)} I_p(OP)\asymp\|b\|_p,\qquad
 \sup_{O\in O(n)} I_p(OP)\asymp n^{1/p-1/2}\|b\|_2 .
\end{equation}
There are rotations \(O_-,O_+\) depending only on \(P\) such that
\(I_p(O_-P)\lesssim\|b\|_p\) and
\(I_p(O_+P)\gtrsim n^{1/p-1/2}\|b\|_2\) simultaneously for all
\(1\le p\le2\).
\end{theorem}

The infimum over tiles is taken \emph{after} the orientation has been
chosen. In particular, a single choice of \(O_+\) must give the lower
bound for every competing tile. For fixed \(p\) both extrema over
\(O(n)\) are attained. Indeed, rotating competitors gives
\(I_p(RP)\le\|RO^{-1}\|_{\ell_p\to\ell_p}I_p(OP)\), proving
continuity. A coordinate reflection preserves the cost, so we can
also restrict to \(SO(n)\).

For \(p=2\), Theorems~\ref{thm:main} and~\ref{thm:rot} give
\(\mu(P^*)\asymp\|b\|_2\). In fact \eqref{eq:explicit} below
gives \(S(P)\ge D\|b\|_2\). For \(p=1\) the two costs can differ by a
factor of order \(\sqrt n\), even among sublattices of \(\Z^n\)
(Section~\ref{sec:examples}).

\subsection{Context and proof}
Feige, Kindler and O'Donnell \cite{FKO} connected the cubic tiling
problem to parallel repetition.
Kindler et al.~\cite[Theorems~1.8 and~1.9]{KORW}
obtained matching orders for rectangular lattices of covolume one,
which gives the result at every scale by dilation. For a covolume-one
lattice with basis matrix \(V\), their general upper bound for \(S(P)\)
is \(2\pi\|V^{-1}\|_{\mathrm F}\), with the Frobenius norm.
Even after optimizing over bases, the ratio of this bound to \(S(P)\)
can be at least \(c\sqrt n\). Indeed, there are unimodular lattices
for which every sublattice has covolume at least one and every
nonzero dual vector has length \(\gtrsim\sqrt n\)
\cite[Proposition~3]{SW}. Here we use that the length of a primitive
dual vector equals the covolume of the sublattice of \(P\)
orthogonal to it. Each dual basis then has Frobenius norm
\(\gtrsim n\), whereas \(b_i=1\) for all \(i\) and
\(S(P)\asymp\sqrt n\).

Alon and Klartag \cite{AK} used Dirichlet eigenfunctions and random
translations to construct toric spines. For a fixed lattice of
covolume one, the preprint \cite[Theorem~3]{SC} states an asymptotic
formula in terms of \eqref{eq:lambda} for the least area on high
Cartesian powers of its torus. For a single copy, the construction in
\cite[\S\S6--7]{SC} gives, after rescaling,
\[
 \frac{\max\{F(P),2S(P)\}}D\le\sqrt{8\lp(P)} .
\]
We prove a converse up to an absolute factor and estimate \(\lp(P)\) directly
in terms of \(P^*\). Our arguments do not use the results of \cite{SC}.

In Section~\ref{sec:tiles} we fold a tile into a bounded cell, smooth its indicator
and interpolate on a periodic triangulation. A superlevel set at a
low threshold projects onto the torus. Comparing the first and last
lifts in each fiber gives a polyhedral approximation with convergent
perimeter. For packings, heat smoothing followed by truncation at
\(1/2\) preserves the packing constraint. An estimate of heat loss
then gives a reverse Cheeger inequality for \(\lp\).

The estimate \(\mu(P^*)\asymp\|b\|_2\) already follows by combining
two results on the covering radius. Dadush \cite[Theorem~5.8]{Da}
gives the lower bound on the dual filtration and reduces the upper
bound to its normalized quotients. Their duals are stable, so the
covering theorem of Letwin, Reis and Rothvoss
\cite[Theorem~1.2]{LRR} bounds each normalized radius by a constant
times the square root of the quotient dimension.

We give an argument that also estimates the packing energy and
controls the gradient separately in each quotient. For the lower
bound, choose a point
\(\theta\) farthest from \(P^*\) and twist the periodization by the
corresponding character of \(P\). For the upper bound we combine
the Gaussian mass estimate of \cite{LRR} with a Dirichlet eigenvalue
estimate of Colbrook and Stepaniants \cite{CS}.

Equality in the spectral lower bound produces a finite sum of plane
waves whose nonzero set admits a choice of lifts. We show that the
topology of the torus forces a zero of order at least \(n\). The
frequencies lie among the points of \(\theta+P^*\) nearest zero.
The vanishing conditions force them to occupy all \(2^n\) classes
modulo \(2P^*\), which in turn forces an orthogonal basis.
Section~\ref{sec:examples} identifies when the outer bounds in
Gorbachev's estimates for Bohman's problem \cite{Go} coincide.

Finally, in Section~\ref{sec:rotation} we slice along the flag of
the filtration. To bound the cost in every orientation we construct
large convex sections with simultaneous width bounds in the fixed
and adapted bases, then interpolate in \(p\). We force high cost by
spreading selected basis vectors over disjoint groups of coordinates.

\section{Tiles, packings and spines}\label{sec:tiles}

We first compare the competitor classes. Let \(\pi_P:\R^n\to\T\)
denote the quotient map and give \(\T\) volume \(D\). A piecewise
\(C^1\) hypersurface is a finite union of images of compact subsets
of \(\R^{n-1}\) under \(C^1\) immersions defined on neighborhoods
of those subsets. We use local charts in the torus. A polyhedral tile
is a finite union of closed full-dimensional polytopes. We count
only its exposed boundary. Polyhedral spines are finite unions of
projected polyhedral patches of dimension at most \(n-1\). In
dimension one we use counting measure. In particular, the two
infima in Theorem~\ref{thm:main} are
\[
 F(P)=\inf_K\HH(\partial K),\qquad
 S(P)=\inf_{A\ \mathrm{spine}}\HH(A).
\]
Here and below \(|\cdot|\) denotes Euclidean norm or Lebesgue
volume, according to the argument.

For a norm \(\Phi\) on \(\R^n\), write
\[
 \mathcal A_\Phi(B)=\int_B\Phi(\nu_B)\,d\HH
\]
on rectifiable hypersurfaces. Either unit normal gives the same
integrand. Define \(F_\Phi,S_\Phi,I_\Phi\) as in the introduction
with this area in place of Euclidean area, retaining the divisor
\(D\) only in \(I_\Phi\). We also use the perimeter of a measurable
set of finite perimeter,
\[
 \Per_\Phi(E)=\mathcal A_\Phi(\partial^* E),
\]
where \(\partial^*E\) is the reduced boundary. We omit the subscript
for the Euclidean norm. We use the structure theorem, lower
semicontinuity and coarea for functions of bounded variation
\cite[Ch.~3]{AFP}. For a norm, the last two properties follow as well
from the dual formula for variation and the usual coarea formula
with a weight.

A measurable tile is a measurable set \(E\) for which
\(\sum_{v\in P}\ind_E(x+v)=1\) almost everywhere. Replacing equality
by \(\le1\) gives the packing condition. Put
\[
 M_\Phi(P)=\inf_{E\ \mathrm{tile}}\Per_\Phi(E),
 \qquad
 \hp_\Phi(P)=\inf_{E\ \mathrm{packing}}\frac{\Per_\Phi(E)}{|E|},
\]
using measurable sets of positive volume and finite perimeter.
A packing has volume at most \(D\) by integration over a period cell.
Cesaroni and Novaga \cite[Theorem~3.2]{CN} prove existence of a
minimizer for the measurable tile problem.

\begin{proposition}\label{prop:classes}
For every norm \(\Phi\) and every full lattice \(P\),
\begin{align}
 M_\Phi(P)&=2S_\Phi(P)=F_\Phi(P)=D I_\Phi(P),\label{eq:classes}\\
 \hp_\Phi(P)&\le I_\Phi(P)\le2\hp_\Phi(P).\label{eq:packing}
\end{align}
The spine infimum in \eqref{eq:classes} is unchanged if only
polyhedral spines are used. Every measurable tile of finite perimeter
can be approximated in symmetric difference by polyhedral tiles
whose perimeters converge to its perimeter.
\end{proposition}

For the cubic lattice, Feige, Kindler and O'Donnell
\cite[proof of Theorem~3.1]{FKO} project a tile boundary to
obtain a spine of half the area. The reverse inequality
\(F\le2S\) is stated without proof
in \cite[\S1.2]{KORW}. We give the details because the lift of a
component of a spine complement need not be assumed bounded, and
a measurable tile need not have a regular topological boundary.

\subsection{A lift and a cut}
For a spine \(A\), every loop in each component of \(\T\setminus A\)
is null-homotopic in \(\T\). Thus the inclusion of each component
lifts to \(\R^n\). Choose one lift per component. Their union \(E\)
is open, projects bijectively onto \(\T\setminus A\), and is a
measurable tile. Its boundary lies in \(\pi_P^{-1}A\), as is seen
in any evenly covered ball disjoint from \(A\).
In particular \(E\) has locally finite perimeter, by applying
\cite[Proposition~3.62]{AFP} to its intersections with balls.

The density of \(E\) at almost every reduced boundary point is
\(1/2\). Three such points cannot project to the same point, since
translating them together would give three disjoint sets of density
\(1/2\) there. The approximate tangent planes of rectifiable
hypersurfaces agree almost everywhere on their intersection.
Consequently the area formula on local isometry charts gives
\[
 \Per_\Phi(E)\le2\mathcal A_\Phi(A).
\]
This proves \(M_\Phi\le2S_\Phi\). See also \cite[\S8]{SC} for the
Euclidean comparison.

Conversely, for a compact fundamental domain \(K\), put
\[
 A_K=\T\setminus\pi_P(\interior K).
\]
The interior projects homeomorphically onto its image, so every
loop avoiding \(A_K\) lifts to a closed loop in \(\R^n\).
The set \(A_K\) is a compact subset of \(\pi_P(\partial K)\),
hence is piecewise \(C^1\) by restriction of the patches. It is
polyhedral when \(K\) is polyhedral, by taking a common subdivision
in a period cell. Every point of \(A_K\) has at least two distinct
representatives on \(\partial K\). Indeed, the closed translates of
\(K\) form a locally finite cover, and a point covered by just one
of them is interior to that translate. Applying the area formula
again yields
\[
 2\mathcal A_\Phi(A_K)\le\mathcal A_\Phi(\partial K).
\]
Thus \(2S_\Phi\le F_\Phi\le D I_\Phi\). It remains to pass from
measurable to polyhedral tiles.

\subsection{Folding and level sets}\label{sub:levels}
We will use the following approximation for both tiles and packings.
All errors in this approximation may tend to zero with \(P\) and
\(\Phi\) fixed.

\begin{lemma}\label{lem:approx}
Let \(E\) be a measurable packing of positive volume and finite
perimeter. It admits bounded open polyhedral approximations \(U_j\)
such that
\[
 |U_j\triangle E|\longrightarrow0,\qquad
 \mathcal A_\Phi(\partial U_j)\longrightarrow\Per_\Phi(E).
\]
One can require the translates of \(\overline{U_j}\) to be pairwise
disjoint. If \(E\) is a tile, one can instead require
\(\pi_P(U_j)=\T\).
\end{lemma}

\begin{proof}
We first reduce to bounded \(E\). Let \(Q\) be a centered fundamental
parallelepiped of \(P\) and use cells \(Q_a=a+mQ\), \(m\) a positive
integer. Fold \(E\) into \(Q_a\) by translations from \(mP\).
The function
\[
 w(x)=\sum_{v\in mP}\ind_E(x+v)
\]
is \(mP\)-periodic and takes values zero and one almost everywhere.
The folded set has indicator \(\ind_{Q_a}w\). Folding preserves volume
and the multiplicity of representatives modulo \(P\).

Take smooth nonnegative mollifiers \(\eta_\delta\) of compact
support. Then \(w_\delta=w*\eta_\delta\) is the periodization
of \(\ind_E*\eta_\delta\). By convexity of \(\Phi\), unfolding gives
\[
 \int_{Q_a}\Phi(\nabla w_\delta)\le\Per_\Phi(E).
\]
Extending by zero adds
\(\int_{\partial Q_a}w_\delta\Phi(\nu_{Q_a})\,d\HH\) to the variation.
For \(a\) uniform in \(mQ\) this term has mean
\[
 \frac{|E|}{m^nD}\,m^{n-1}\mathcal A_\Phi(\partial Q).
\]
Restricting \(a\) to \(\tfrac m2 Q\) multiplies the bound by at most
\(2^n\). Lower semicontinuity on each cell and Fatou's lemma in \(a\)
therefore give a choice of such an \(a\) for which the folded set
has perimeter at most \(\Per_\Phi(E)+O_{P,\Phi,n}(m^{-1})\).
Each of these cells contains \(\tfrac m2 Q\).
The symmetric difference has volume at most \(2|E\setminus\tfrac m2 Q|\).
This proves the reduction by lower semicontinuity.

Now let \(E\) be bounded. Smooth its indicator and then interpolate
the smoothed function by continuous piecewise affine functions on
successively finer \(P\)-periodic triangulations. One may use a
subdivided grid in lattice coordinates with a fixed triangulation
pattern. Choosing the mesh after each smoothing gives functions
\(0\le g_j\le1\) supported in one fixed ball, with
\begin{equation}\label{eq:strict}
 g_j\longrightarrow\ind_E\quad\text{in }L^1,\qquad
 \int\Phi(\nabla g_j)\longrightarrow\Per_\Phi(E).
\end{equation}
Indeed convolution decreases variation, lower semicontinuity gives
convergence, and for each smooth function the interpolation error
tends to zero in \(W^{1,1}\).
Periodization of the smoothed function is at most one, and is one
for a tile. The same holds for \(g_j\) everywhere, since it holds
at every vertex and the triangulation is periodic.

For \(0<s<1\), the sets \(U_{j,s}=\{g_j>s\}\) converge to \(E\)
in measure, uniformly for \(s\) in any compact subinterval of
\((0,1)\). For a fixed such interval \(J\) of positive length,
coarea in \eqref{eq:strict} and Fatou's lemma on \((0,1)\setminus J\)
give
\[
 \limsup_j\int_J\Per_\Phi(U_{j,s})\,ds
 \le |J|\Per_\Phi(E).
\]
Choose \(s_j\in J\) away from vertex values so that
\(\Per_\Phi(U_{j,s_j})\le\Per_\Phi(E)+o(1)\).
At these levels the full boundary area equals
the perimeter. For the packing assertion take \(J\subset(1/2,1)\).
Then two distinct lifts in the closure would have sum of values
at least \(2s_j>1\).
For the covering assertion let \(N\) bound the number of points of
any fiber in the fixed ball and take \(J\subset(0,1/N)\). Some point
of each fiber then has value at least \(1/N\).
The interval \(J\) may depend on the folded set. A diagonal
choice completes the proof.
\end{proof}

\subsection{Selecting representatives}
The next selection uses both orders on the same set of lifts.
This avoids a factor of two in approximating a tile.

\begin{lemma}\label{lem:selection}
Let \(U\) be a bounded open polyhedral set with \(\pi_P(U)=\T\).
There is a polyhedral fundamental domain \(K\subset\overline U\)
such that
\[
 \mathcal A_\Phi(\partial K)\le\mathcal A_\Phi(\partial U).
\]
\end{lemma}

\begin{proof}
Order each fiber lexicographically in \(\R^n\). Over the complement
of \(\pi_P(\partial U)\) select the first representative in \(U\)
and let \(K\) be the closure of these representatives. The choice
is locally constant in lattice coordinates on this complement.
Only finitely many translates of \(\partial U\) meet \(\overline U\).
Their common polyhedral subdivision shows that \(K\) is a finite
union of full-dimensional polytopes. Its projection covers by
compactness and density. Its translated interiors are disjoint,
since an open overlap would meet a fiber off \(\pi_P(\partial U)\).

Write \(B_-\) for the points of \(\partial U\) with no earlier
representative in \(U\). No point of \(K\) can have an earlier
representative in \(U\), since such a competitor persists in a
neighborhood. Thus \(\partial K\setminus U\subset B_-\), and
\(\partial K\cap U\) projects injectively. If \(x\in\partial K\cap U\),
some earlier representative must lie on \(\partial U\).
Otherwise all earlier competitors stay outside \(\overline U\)
in a neighborhood of \(x\), making \(x\) interior to \(K\).
This earlier representative lies in \(B_-\). Hence
\(\partial K\cap U\) maps injectively into \(B_-\) by finitely
many piecewise translations, choosing the first such representative
in case of ties. It follows that
\(\mathcal A_\Phi(\partial K)\le2\mathcal A_\Phi(B_-)\).

Reversing the order gives the bound \(2\mathcal A_\Phi(B_+)\)
with the analogous last representatives. The two subsets of
\(\partial U\) are disjoint, since every fiber has a representative
in \(U\). The better of the two choices proves the assertion.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:classes}]
Apply the covering part of Lemma~\ref{lem:approx} to a measurable
tile \(E\), followed by Lemma~\ref{lem:selection}. Since
\(K_j\subset\overline U_j\) and \(|K_j|=|E|\),
\[
 |K_j\triangle E|\le2|U_j\triangle E|.
\]
Lower semicontinuity gives convergence of the perimeters. This proves
\(D I_\Phi\le M_\Phi\), completing \eqref{eq:classes}. The cuts
\(A_{K_j}\) prove the assertion about polyhedral spines.

For \eqref{eq:packing}, the lower bound follows by using tiles as
packings. For the upper bound, by Lemma~\ref{lem:approx} it suffices
to consider a bounded open polyhedral set \(U\) whose closure packs
with disjoint translates. We use the random translations of
Alon and Klartag \cite[proof of Theorem~3]{AK}.
Let \(p_0=|U|/D\). Take independent uniform translations on \(\T\),
with representatives in a bounded cell. Almost surely a finite
initial segment of the projected open sets covers \(\T\), since the
translation points are dense and \(\T\) is compact.
Choose the lift from the first translate that covers a point.
Off the projected faces this defines full-dimensional polyhedral
pieces. Their closures again form a fundamental domain.

A new interface can occur only at a boundary point of the current
translate that no earlier open set covers. Each such interface costs
at most twice its area on the tile. Indeed, on a common subdivision the
two adjacent open cells each supply one lift, and faces of smaller
dimension have zero area. Conditional on the \(j\)-th translation,
each point on its boundary is missed by all preceding translates
with probability \((1-p_0)^{j-1}\).
Integrating, and including also the zero contributions after the
first full cover, gives
\[
 D I_\Phi(P)\le
 2\mathcal A_\Phi(\partial U)\sum_{j\ge1}(1-p_0)^{j-1}
 =2D\frac{\mathcal A_\Phi(\partial U)}{|U|}.
\]
Taking the infimum proves \eqref{eq:packing}.
\end{proof}

\subsection{Removing the regularity assumptions}
In the Euclidean problem we can dispense with the patches altogether.
In particular the number of pieces allowed in a piecewise \(C^1\)
spine makes no difference.

\begin{corollary}\label{cor:arbitrary}
The value of \(F(P)\) is unchanged if all compact sets tiling by
\(P\) with disjoint interiors are admitted. The value of \(S(P)\)
is unchanged if one admits every subset of \(\T\) meeting all
noncontractible loops, measuring area by Hausdorff outer measure.
\end{corollary}

\begin{proof}
A compact tile \(K\) with \(\HH(\partial K)<\infty\) tiles almost
everywhere and satisfies \(\Per(K)\le\HH(\partial K)\)
\cite[Proposition~3.62]{AFP}. Thus \eqref{eq:classes} gives the
first assertion.

For the second, enlarge a blocking set of finite area to a Borel
set \(A\) of the same area. Write \(B=\pi_P^{-1}A\).
Partition \(\R^n\setminus B\) into classes under connection by
polygonal paths in this complement. No class meets a nontrivial
translate of itself, since such a path would project to a
noncontractible loop avoiding \(A\). Choose one class from each
\(P\)-orbit and let \(E\) be their union. Its translates partition
\(\R^n\setminus B\). We prove that \(E\) is
measurable and its perimeter measure is concentrated on \(B\).

If \(\ind_E(x)\ne\ind_E(y)\), then \([x,y]\) meets \(B\).
Consider a half-open cube \(Q\) of side \(r\), and cover \(B\cap Q\)
by open balls of radii \(s_i<r\). For fixed \(h=y-x\) of length
at most \(\sqrt n\,r\), the set of \(x\) for which \([x,x+h]\)
meets the \(i\)-th ball has volume at most \(C_n r s_i^{n-1}\),
by sweeping the ball along the segment \([0,-h]\). Integrating in
\(h\), the pairs in \(Q^2\) whose segment meets any covering ball
have measure at most \(C_n r^{n+1}\sum_i s_i^{n-1}\). Hence for
some \(x\in Q\) the constant \(\ind_E(x)\) agrees with \(\ind_E\)
on \(Q\) except on a set of outer volume at most
\(C_n r\sum_i s_i^{n-1}\). Taking the infimum over covers bounds
the smaller of the outer volumes of \(E\cap Q\) and \(Q\setminus E\)
by \(C_n r\HH(B\cap Q)\). On any fixed unit cube, the resulting
dyadic approximations have total outer error tending to zero, since
\(\HH\) is locally finite on \(B\). This proves measurability.

Now take \(\varphi\in C_c^1(U)\) for a bounded open set \(U\).
For sufficiently small \(h\), segments starting in
\(\operatorname{supp}\varphi\) with displacement \(h\) lie in \(U\).
Covering \(B\cap U\) by balls of radii less than \(|h|\) and using
the same estimate gives
\[
 \int_{\operatorname{supp}\varphi}
   |\ind_E(x+h)-\ind_E(x)|\,dx
 \le C_n |h|\,\HH(B\cap U).
\]
Testing difference quotients against \(\varphi\) in each coordinate
direction gives \(\Per(E;U)\le C_n\HH(B\cap U)\). Thus \(E\) is
a measurable tile of locally finite perimeter, with perimeter
measure concentrated on \(B\). The dimension-dependent bound is
needed only for this conclusion. At almost every point of the
reduced boundary the density is \(1/2\), so the multiplicity
argument above gives \(\Per(E)\le2\HH(A)\). Apply
\eqref{eq:classes} once more.
\end{proof}

\section{Perimeter and packing energy}\label{sec:heat}

Let \(\hp(P)\) denote the Euclidean packing quotient of
Section~\ref{sec:tiles}. The following comparison requires no
information about the shape of the lattice.

\begin{proposition}\label{prop:cheeger}
For every \(P\) one has
\begin{equation}\label{eq:cheeger}
 \frac14\hp(P)^2\le\lp(P)\le\pi\hp(P)^2.
\end{equation}
In particular,
\begin{equation}\label{eq:direct}
 \frac1{\sqrt\pi}\sqrt{\lp(P)}
 \le I_2(P)\le 4\sqrt{\lp(P)}.
\end{equation}
\end{proposition}

\begin{proof}
For each admissible \(f\) in \eqref{eq:lambda}, the positive
superlevel sets of \(f^2\) pack. Since
\(\int_0^\infty|\{f^2>s\}|\,ds=1\), coarea applied to
\(f^2\in W^{1,1}\) gives, for every norm \(\Phi\),
\begin{equation}\label{eq:coarea}
 \hp_\Phi(P)\le\int_{\R^n}\Phi(\nabla(f^2))
 \le2\left(\int_{\R^n}\Phi(\nabla f)^2\right)^{1/2}.
\end{equation}
The Euclidean case gives the first inequality of \eqref{eq:cheeger}.

For the converse let \(E\) be any packing of positive volume \(v\)
and finite perimeter. Set \(H=\Per(E)/v\) and
\[
 g_t=e^{t\Delta}\ind_E,\qquad
 u_t=(g_t-1/2)_+,\qquad Y(t)=\|u_t\|_{L^2}^2.
\]
Convolution preserves the bound \(\sum_{a\in P}g_t(x+a)\le1\), so
\(\{u_t>0\}\) packs for every \(t>0\). The chain rule and integration
by parts give
\[
 Y'(t)=2\int u_t\Delta g_t
       =-2\int|\nabla u_t|^2\le-2\lp(P)Y(t).
\]
Indeed the derivative of \(s\mapsto(s-1/2)_+^2\) is Lipschitz and
\(g_t\) is differentiable in \(L^2\) for \(t>0\). By continuity at
zero, \(Y(0)=v/4\).

On the other hand the Euclidean heat loss satisfies
\begin{equation}\label{eq:loss}
 \int_E(1-g_t)
 =\tfrac12\E|E\triangle(E+Z)|
 \le\sqrt{t/\pi}\,\Per(E),\qquad Z\sim N(0,2t\,\mathrm{Id}).
\end{equation}
This estimate is recorded in \cite[(1.5)]{MPPP}. Indeed, integration
along segments and approximation by convolution give
\[
 |E\triangle(E+z)|\le
 \int_{\partial^*E}|\ip{z}{\nu_E}|\,d\HH .
\]
Taking the Gaussian expectation proves \eqref{eq:loss}. Since
\(u_t\ge g_t-1/2\) on \(E\), we obtain
\[
 1-2H\sqrt{t/\pi}\le\frac2v\int_Eu_t
 \le 2\sqrt{Y(t)/v}\le e^{-t\lp(P)}.
\]
Taking \(t=9\pi/(64H^2)\) gives
\(\lp(P)\le(128\log 2)/(9\pi)\,H^2<\pi H^2\).
Now take the infimum over \(E\) and apply \eqref{eq:packing}.
\end{proof}

\subsection{Products}
The energy is additive for orthogonal products. The area is
superadditive after normalization and squaring. These assertions
hold for arbitrary factors, which need not be copies of one lattice.

\begin{corollary}\label{cor:products}
Let \(P=P_1\oplus\cdots\oplus P_m\) be an orthogonal direct sum.
Write \(a(P)=F(P)/\det P=2S(P)/\det P\). Then
\begin{align*}
 \lp(P)&=\sum_{j=1}^m\lp(P_j),\\
 \left(\sum_{j=1}^m a(P_j)^2\right)^{1/2}
 &\le a(P)\le4\sqrt\pi
       \left(\sum_{j=1}^m a(P_j)^2\right)^{1/2}.
\end{align*}
\end{corollary}

\begin{proof}
Products of normalized test functions give the upper estimate for
the energy. Conversely, almost every slice of an admissible \(f\)
parallel to the \(j\)-th factor has positivity set packing by \(P_j\).
The Sobolev slicing theorem gives
\(\int|\nabla_j f|^2\ge\lp(P_j)\int |f|^2\), where \(\nabla_j\)
is the gradient in that factor. Summing proves equality and
\eqref{eq:direct} gives the upper area bound.

For the lower bound take a polyhedral tile \(K\). Let \(W_j\) be the
span of \(P_j\), let \(P'_j\) be the sum of the other factors, and
write \(K_y=\{x\in W_j:x+y\in K\}\) for \(y\in W_j^\perp\).
For almost every \(y\) in a period cell of \(P'_j\), the slices
\(K_{y+v}\), \(v\in P'_j\), are pairwise disjoint up to null sets
and their union tiles by \(P_j\) almost everywhere. This follows
by summing the tile identity first in \(v\), then in \(P_j\).
Since \(K\) is bounded, only finitely many slices are nonempty, and
\[
 \sum_{v\in P'_j}\Per(K_{y+v})
 \ge\Per\left(\bigcup_{v\in P'_j}K_{y+v}\right)
 \ge M(P_j)=F(P_j)
\]
by \eqref{eq:classes}. Integrating over the cell and using coarea,
\[
 \int_{\partial K}|\operatorname{proj}_{W_j}\nu_K|\,d\HH
 =\int_{W_j^\perp}\Per(K_y)\,dy
 \ge \frac{D}{\det P_j}F(P_j).
\]
The vector of integrals on the left has Euclidean norm at most
\(\HH(\partial K)\) by the triangle inequality. Divide by \(D\)
and take the infimum over \(K\).
\end{proof}

\section{The dual covering radius}\label{sec:spectral}

In this section we prove
\begin{equation}\label{eq:energy-chain}
 \frac{2\pi}{e}\|b\|_2^2
 \le 4\pi^2\mu(P^*)^2
 \le \lp(P)
 \lesssim \|b\|_2^2 .
\end{equation}
The first inequality uses only the volume available in the successive
projections of a dual cell. The last one will give test functions
with separate energy bounds on the orthogonal blocks of the
filtration. We will need these bounds when we rotate the lattice.

\subsection{The canonical filtration}
Recall that a lattice \(L\) is stable if it has covolume one and
every nonzero sublattice has covolume at least one in its span.
We use the canonical filtration of Euclidean lattices
\cite{Gr}, \cite[Proposition~2.5]{RSD}. Let \(\K\) consist of \(n\)
and the positive indices
where the slope of \(h\) in \eqref{eq:scales} changes. For \(k\in\K\)
let \(k^-\) be the preceding index, or zero at the first index, and
write \(d_k=k-k^-\). Thus \(b_i=b_k\) when \(k^-<i\le k\).
There are nested subspaces \(V_k\) of dimension \(k\), with
\(V_0=\{0\}\), such that
\begin{align}
 \det(P\cap V_k)&=\Delta_k(P)=\prod_{i\le k} b_i^{-1},
 \label{eq:prefixdet}\\
 W_k&=V_k\cap V_{k^-}^{\perp},\qquad
 \operatorname{proj}_{W_k}(P\cap V_k)=b_k^{-1} L_k ,
 \label{eq:blocks}
\end{align}
where \(L_k\) is stable in \(W_k\).

Here is a construction. In \(P\) choose a nonzero sublattice
minimizing the root \((\det L)^{1/\rank L}\), taking the largest
rank in case of ties. Minima exist by discreteness in each exterior
power. The sublattice is saturated, since otherwise saturation
decreases its covolume. Continue in the orthogonal projection of
\(P\) onto the complement of its span, lifting the successive spans
to give the flag. The roots increase strictly. Otherwise the inverse
image of the next block would have smaller root or equal root and
larger rank, by multiplication of covolumes in the quotient.
Dividing each block by its root makes it stable. Index the resulting
subspaces by their dimensions and use \(k^-,W_k\) as above for
these ranks.

To identify the roots, let \(A\) be any rank \(i\) sublattice.
Write \(A_k=A\cap V_k\). The projection of \(A_k\) onto \(W_k\)
has kernel \(A_{k^-}\) and image in the discrete block lattice.
Extend a basis of the kernel to a basis of \(A_k\). Projecting the
additional vectors off \(V_{k^-}\) can only decrease their volume
compared with projecting off the span of \(A_{k^-}\). Thus the product
of the image covolumes is at most \(\det A\). A part of rank \(a\) in
a block of root \(t\) has covolume at least \(t^a\). Filling the
blocks in increasing order of their roots therefore gives a lower
bound for \(\Delta_i\), with equality at each block end by the flag
itself. Taking logarithms proves \eqref{eq:prefixdet}--\eqref{eq:blocks}.
Strict increase of the roots forces a minimizer of rank \(k\in\K\)
to have no rank in later blocks. It must equal \(P\cap V_k\), so
the flag is uniquely determined.

We record a consequence of the ordering. All coordinates adapted to
the flag will be orthonormal, so that \(V_k\) is spanned by the
first \(k\) basis vectors.

\begin{lemma}\label{lem:prefix}
Suppose \(a_i,c_i>0\), where \(c_i\) is nonincreasing and constant
on each block. If \(\prod_{i\le k}a_i\ge\prod_{i\le k}c_i\) at
every \(k\in\K\), then for every \(s>0\) and every nonnegative
nonincreasing weight \(w_i\) constant on the blocks,
\[
 \sum_i w_i a_i^s\ge\sum_i w_i c_i^s.
\]
\end{lemma}

\begin{proof}
Use \(a_i^s-c_i^s\ge s c_i^s\log(a_i/c_i)\).
Summation by parts against \(w_ic_i^s\) involves only the partial
sums of the logarithms at block ends, all of which are nonnegative.
\end{proof}

\subsection{The radius lower bound}
The lower estimate of Dadush \cite[Theorem~5.8, (12)]{Da} applied
to the dual filtration gives \(\mu(P^*)\gtrsim\|b\|_2\). We give
a direct proof with the constant in \eqref{eq:energy-chain}.

Take \(X\) uniform on the centered Voronoi cell of \(P^*\) and
put \(s_i=\E X_i^2\) in coordinates adapted to the flag.
The projection \(Y\) of \(X\) onto \(V_k\) is uniform modulo
\((P\cap V_k)^*\), with the dual taken in \(V_k\). Indeed orthogonal
projection induces a surjective homomorphism of the corresponding
tori and hence preserves normalized Haar measure. The density of
\(Y\) therefore sums to \(\Delta_k(P)\) under this periodization
and is in particular at most \(\Delta_k(P)\). Jensen's inequality
and Gaussian integration give
\[
 e^{-k/2}
 \le \E\exp\left(-\sum_{i\le k}\frac{X_i^2}{2s_i}\right)
 \le \Delta_k(P)(2\pi)^{k/2}\prod_{i\le k}\sqrt{s_i}.
\]
Apply Lemma~\ref{lem:prefix} to \(a_i=s_i\) and
\(c_i=b_i^2/(2\pi e)\), with \(s=1\) and unit weights. We obtain
\[
 \mu(P^*)^2\ge\E|X|^2\ge\frac1{2\pi e}\sum_i b_i^2 .
\]

\subsection{Twisted periodization}\label{sub:twist}
For an origin-symmetric convex body \(K\) packing by \(P\), there
is a precedent in Gorbachev's estimates for Bohman's problem
\cite[Theorem~2.2 and \S4]{Go}. Choose \(r\ge1\) so that \(2rK\)
first meets \(P\setminus\{0\}\). With lattice \(P^*\) and frequency
body \(2rK\) those estimates give
\[
 \mu(P^*)^2\le \pi^{-2}\lambda_1^{\rm Dir}(\interior(2rK))
 =\frac{\lambda_1^{\rm Dir}(\interior K)}{4\pi^2r^2},
\]
where \(\lambda_1^{\rm Dir}\) denotes the first eigenvalue of
\(-\Delta\). We prove the lower bound for arbitrary packing
functions, retaining the equality information.

For an admissible \(f\) and \(\theta\in\R^n\), set
\begin{equation}\label{eq:twist}
 v_\theta(x)=\sum_{a\in P}
 e^{-2\pi i\ip{\theta}{x+a}} f(x+a),\qquad
 u_\theta(x)=e^{2\pi i\ip{\theta}{x}}v_\theta(x).
\end{equation}
The function \(v_\theta\) is periodic. The series converges in
\(H^1_{\rm loc}\). In fact at most one translate is nonzero almost
everywhere and the weak gradient vanishes almost everywhere on the
zero set. On a bounded open set the summands are thus orthogonal
in \(H^1\), and the sum of squared norms is finite by bounded
overlap of the translates of that set. In particular
\begin{equation}\label{eq:unfold}
 \int_\T|v_\theta|^2=1,\qquad
 \int_\T|(\nabla+2\pi i\theta)v_\theta|^2
 =\int_{\R^n}|\nabla f|^2 .
\end{equation}
The Fourier modes on \(\T\) have shifted eigenvalues
\(4\pi^2|\xi+\theta|^2\), \(\xi\in P^*\). This is the flat-torus
magnetic spectrum, also recorded in \cite[Theorem~19]{CPS}.
Parseval's identity bounds the last integral from below by
\(4\pi^2\dist(\theta,P^*)^2\). Maximizing over \(\theta\) gives the
middle inequality in \eqref{eq:energy-chain}.

\subsection{A Dirichlet bound in a fixed Voronoi cell}
The upper bound requires a test function in a specified position.
An affine change of coordinates would in general alter the period
lattice. Our input is the Gaussian mass bound of Letwin, Reis and
Rothvoss \cite[Corollary~4.4, (4.6)]{LRR}. For every stable lattice
\(L\) of rank \(d\ge2\) and every \(s>0\),
\begin{equation}\label{eq:LRR}
 \sum_{\ell\in L}e^{-\pi|\ell|^2/s^2}
 \le\big(1-e^{-1/(2es^2)}\big)^{-d}.
\end{equation}
We pass from this sum to the standard Gaussian measure \(\gamma_d\)
of dilates of the Voronoi cell and then use the method of Colbrook
and Stepaniants \cite[Lemma~5.1]{CS}.

\begin{lemma}\label{lem:stable}
If \(L\) is stable of rank \(d\) and \(V=\Vor(L)\) is its centered
Voronoi cell, then \(\lambda_1^{\rm Dir}(\interior V)\lesssim d\).
\end{lemma}

\begin{proof}
The unit interval gives the result for \(d=1\).
Let \(g\) be the standard Gaussian density, \(W=tV\), and
\(G(x)=\sum_{u\in tL}\sqrt{g(x+u)}\). For \(x\in W\) one has
\(g(x+u)\le g(x)\) for every \(u\in tL\). Hence
\[
 1=\int_W\sum_{u\in tL}g(x+u)\,dx
 \le\int_W\sqrt{g(x)}G(x)\,dx
 \le\gamma_d(W)^{1/2}\|G\|_{L^2(W)} .
\]
Group the terms of \(G^2\) by the difference of their indices.
Unfolding one lattice sum and completing the square gives
\[
 \int_W G^2
 =\sum_{u\in tL}\int_{\R^d}\sqrt{g(x)g(x+u)}\,dx
 =\sum_{\ell\in L}e^{-t^2|\ell|^2/8}.
\]
With \(s=\sqrt{8\pi}/t\) in \eqref{eq:LRR}, it follows that
\begin{equation}\label{eq:decay}
 -\log\gamma_d(tV)
 \le-d\log(1-e^{-t^2/(16\pi e)})\lesssim d\,t^{-4}
 \qquad(t\ge1).
\end{equation}

The conclusion now follows from \cite[Lemma~5.1]{CS} with exponent
four. We give the short argument for this case, using \(|V|=1\).
Let \(B\) be Brownian motion from zero with generator \(\Delta/2\).
On each dyadic interval \(I=[a,b]\subset[0,1]\) of length \(2^{-j}\)
define the normalized midpoint residual
\[
 Z_I=2^{1+j/2}\big(B_{(a+b)/2}-(B_a+B_b)/2\big).
\]
By Gaussian conditioning, \(B_1\) and all the \(Z_I\) are independent
standard Gaussian vectors. Require \(B_1\in V\) and \(Z_I\in 2^{j/3}V\)
for every \(I\). By \eqref{eq:decay} the negative logarithm of the
probability of this event is at most
\[
 Cd\left(1+\sum_{j\ge0}2^j\,2^{-4j/3}\right)\lesssim d .
\]
The first linear interpolant lies in \(V\). Each refinement changes
the interpolant pointwise by an element of \(2^{-1-j/6}V\).
Convexity and continuity thus keep the path in \(RV\), where
\(R=1+\sum_{j\ge0}2^{-1-j/6}\).

Let \(\tau\) be the exit time from \(\Omega=2R\,\interior V\) and
\(g_t\) the free heat kernel for \(\Delta/2\). Splitting at time
\(1/2\), bounding the killed heat kernel by the free one and using
the \(L^2\) norm of the Dirichlet semigroup, we get
\[
 e^{-Cd}\le\Pr(\tau>1)
 \le\|g_{1/2}\|_{L^2}\,|\Omega|^{1/2}
        e^{-\lambda_1^{\rm Dir}(\Omega)/4}.
\]
Now \(\|g_{1/2}\|_{L^2}=(2\pi)^{-d/4}\) and \(|\Omega|=(2R)^d\).
Hence \(\lambda_1^{\rm Dir}(\Omega)\lesssim d\). Scaling back by
the absolute factor \(2R\) proves the lemma.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
Consider the orthogonal product
\[
 Q=\prod_{k\in\K} b_k^{-1}\Vor(L_k)\subset\bigoplus_{k\in\K}W_k.
\]
This is a fundamental domain of \(P\), even in the presence of
shears between the blocks \cite[Claim~2.6]{RSD}. Indeed, reduce first
in the last quotient, subtracting a lift of the chosen lattice
vector. Then reduce in the kernel, continuing in reverse order.
Two interior representatives differing by a period must agree in
the last quotient and hence, successively, in every block.

By Lemma~\ref{lem:stable} and scaling, choose a nonnegative
\(L^2\)-normalized test function in \(H^1_0\) of each open factor
with energy at most \(C d_k b_k^2\). Their product, extended by zero,
is admissible in \eqref{eq:lambda} and satisfies
\begin{equation}\label{eq:budget}
 \int_{\R^n}|\operatorname{proj}_{W_k}\nabla f|^2
 \le C d_k b_k^2\qquad(k\in\K).
\end{equation}
Summing proves \eqref{eq:energy-chain}. Together with
\eqref{eq:direct} and \eqref{eq:classes} this gives~\eqref{eq:main}.
\end{proof}

\section{Equality in the spectral lower bound}\label{sec:equality}

At equality the periodic function \(v_\theta\) of \eqref{eq:twist}
is a trigonometric polynomial. Its quasiperiodic counterpart
\(u_\theta\) is an eigenfunction of the ordinary Laplacian.
The packing gives a lattice label to each component of
\(\{u_\theta\ne0\}\). We will use these labels to relate the
vanishing order of \(u_\theta\) to the geometry of \(P^*\).
We first show that a minimizing function is available.

\begin{lemma}\label{lem:attain}
Every full lattice admits a minimizer in \eqref{eq:lambda}.
\end{lemma}

\begin{proof}
Write \(\lambda=\lp(P)\) and take a minimizing sequence \(f_j\).
As \(|\{f_j>0\}|\le D\), one has \(\|f_j\|_{L^1}\le\sqrt D\).
For a fixed smooth nonnegative mollifier \(\eta\) of sufficiently
small support and integral one, \(g_j=\eta*f_j\) satisfies
\(\|g_j\|_{L^2}\ge1/2\) for every \(j\). This follows from the
uniform gradient bound and the \(L^2\) translation estimate.
Thus \(\|g_j\|_\infty\ge1/(4\sqrt D)\). After translations by \(P\),
\(g_j\) takes a value at least \(1/(8\sqrt D)\) in a fixed bounded
cell. Cauchy--Schwarz in the convolution gives a positive lower
bound on the \(L^2\) mass of \(f_j\) in a fixed ball.

Pass to a subsequence converging weakly in \(H^1\), strongly in
\(L^2_{\rm loc}\) and almost everywhere to \(f\ne0\). Its positivity
set still packs, by countability of \(P\). To allow for possible loss
of mass at infinity, put
\[
 J(g)=\int|\nabla g|^2-\lambda\int |g|^2.
\]
Choose nonnegative smooth cutoffs \(\chi_R,\psi_R\) with
\(\chi_R^2+\psi_R^2=1\), \(\chi_R=1\) on \(B_R\), \(\chi_R=0\)
outside \(B_{2R}\), and gradients bounded by \(C/R\).
One can take the cosine and sine of a smooth cutoff angle.
Both truncated functions have positive sets that pack. Thus
\[
 0\le J(\chi_R f_j)\le J(\chi_R f_j)+J(\psi_R f_j)
 =J(f_j)+\int f_j^2\big(|\nabla\chi_R|^2+|\nabla\psi_R|^2\big).
\]
For fixed \(R\), local strong \(L^2\) convergence and lower
semicontinuity of the energy give \(J(\chi_R f)\le C/R^2\).
As \(R\to\infty\), \(\chi_R f\to f\) in \(H^1\), whence
\(J(f)=0\). Normalizing \(f\) proves the lemma.
\end{proof}

\subsection{A zero forced by the torus}
We use the following form of the cup-length obstruction. The
vanishing order at a point where a function is nonzero is zero.

\begin{lemma}\label{lem:order}
Let \(u\) be a nonzero analytic solution of
\(-\Delta u=c u\) on \(\R^n\), possibly complex valued. Suppose
\(u(x+a)=\chi(a)u(x)\) for a unitary character \(\chi\) of \(P\).
If there is a locally constant map
\[
 \ell:\{u\ne0\}\longrightarrow P,\qquad
 \ell(x+a)=\ell(x)+a\quad(a\in P),
\]
then \(u\) has a zero of order at least \(n\).
\end{lemma}

\begin{proof}
The point is to extend the labeling separately to each set of
constant vanishing order. Let \(X_j\) be the set of points of order
\(j\). The given labeling handles \(X_0\). For \(j\ge1\) and
\(x\in X_j\), denote by \(H_x\) the first nonzero homogeneous Taylor
term of \(u\) at \(x\). It is harmonic by the differential equation.
For \(H_x(\omega)\ne0\), \(\omega\in S^{n-1}\), let
\(a(x,\omega)\) be the label of \(x+t\omega\) for small \(t>0\).
This is well defined and locally constant in the pair
\((x,\omega)\) on the indicated set. Indeed
\[
 u(y+t\eta)=t^j\big(H_y(\eta)+O(t)\big)
\]
uniformly for \(y\in X_j\) near \(x\) and \(\eta\) near \(\omega\).
The whole segment \(0<t\le t_0\) stays in the nonzero set for a
common \(t_0>0\), and at \(t_0\) we can use local constancy of \(\ell\).

Every component \(B\) of \(\{H_x\ne0\}\) on the unit sphere has
normalized spherical measure at least \(2^{-n-j}\). To see this,
extend the restriction of \(|H_x|\) to the open cone over \(B\)
by zero elsewhere. The resulting continuous function is
subharmonic. It is subharmonic in the cone and satisfies the local
submean inequality at all its zeros by nonnegativity. Let
\(M>0\) be its maximum on the sphere, attained at \(\omega_0\).
Averaging over the unit ball about \(\omega_0\), contained in the
ball of radius two about zero, gives
\[
 M\le 2^j M\,2^n\sigma(B),
\]
where \(\sigma\) is spherical probability measure.

Consequently the set \(L(x)\) of labels \(a(x,\omega)\) is finite
and nonempty, and every label occurs on directions of measure at
least \(2^{-n-j}\). It is locally constant as a set on \(X_j\).
Indeed, if \(x_m\to x\) there, each label at \(x\) persists by
fixing one direction that realizes it. Since the zero set of the
nonzero polynomial \(H_x\) has Lebesgue measure zero, homogeneity
gives \(H_x(\omega)\ne0\) for almost every \(\omega\). In each such
direction the labels at \(x_m\) eventually agree with that at \(x\).
By dominated convergence the measure of
directions giving additional labels tends to zero. The uniform
lower bound excludes any additional label for large \(m\).

The lexicographically least element \(\ell_j(x)\) of \(L(x)\) is
therefore locally constant on \(X_j\) and satisfies
\(\ell_j(x+a)=\ell_j(x)+a\). Put \(\ell_0=\ell\). For every nonempty
\(X_j\), let \(A_j=\{x\in X_j:\ell_j(x)=0\}\).
The sets \(A_j+a\), \(a\in P\), partition \(X_j\). The open set
\[
 V_j=\{x:\dist(x,A_j)<\dist(x,X_j\setminus A_j)\}
\]
contains \(A_j\) by relative local constancy. Its distinct
\(P\)-translates are disjoint, since two such strict comparisons
would order the distances to the two corresponding classes in
opposite ways. Thus \(U_j=\pi_P(V_j)\) contains
\(\pi_P(X_j)\) and its inclusion in \(\T\) has a lift to \(\R^n\).
For an empty stratum take \(U_j=\varnothing\).

If all orders were less than \(n\), the sets \(U_0,\ldots,U_{n-1}\)
would cover \(\T\). Choose independent constant one-forms
\(\omega_0,\ldots,\omega_{n-1}\) on the torus. By the lift,
\(\omega_j=dh_j\) on \(U_j\). Shrink the finite open cover and
choose smooth cutoffs \(\rho_j\) supported in \(U_j\), equal to one
on the corresponding shrunken sets. Replace \(\omega_j\) by
\(\omega_j-d(\rho_j h_j)\), extending \(\rho_j h_j\) by zero.
The modified forms have identically zero wedge product, although
its integral is unchanged by Stokes' theorem and was nonzero.
This contradiction completes the proof.
\end{proof}

\subsection{A nearest shell}
A point of a translated lattice nearest the origin will be called
a nearest point. The following lemma connects the order of a zero
with the number of nearest points.

\begin{lemma}\label{lem:shell}
Let \(L\subset\R^n\) be a full lattice and \(X\) the set of nearest
points of \(\theta+L\). If a nonzero sum
\[
 u(x)=\sum_{s\in X} c_s e^{2\pi i\ip{s}{x}}
\]
has a zero of order at least \(n\), then \(X\) consists of all
vertices of a rectangular box whose edges at one vertex form a
basis of \(L\).
\end{lemma}

\begin{proof}
Write \(s=\theta+B m_s\) in a basis matrix \(B\) of \(L\), with
\(m_s\in\Z^n\). The \(m_s\) are distinct modulo two, since otherwise
the midpoint of two different nearest points would be a strictly
closer point of the same translate. At the zero \(x_0\), the
derivative conditions give
\begin{equation}\label{eq:moments}
 \sum_{s\in X} c_s e^{2\pi i\ip{s}{x_0}} Q(m_s)=0
 \quad\text{for every polynomial }Q\text{ of degree }<n,
\end{equation}
since \(m_s\) depends affinely on \(s\).

Suppose a binary vector \(b\) is missing among the residues.
Over \(\mathbb F_2\), the indicator of a vertex \(a\) of the binary
cube is represented by
\[
 \delta_a(z)=\prod_{i:a_i=1}z_i\prod_{i:a_i=0}(1-z_i).
\]
For each present vertex \(a\), \(\delta_a+\delta_b\) has degree
at most \(n-1\) over \(\mathbb F_2\), since the top terms cancel.
These polynomials interpolate all functions on the present vertices.
Lifting their coefficients to integers yields an evaluation matrix
on the \(m_s\) with odd determinant. This contradicts
\eqref{eq:moments} over \(\mathbb C\). Hence \(|X|=2^n\). These
points span affinely, since the differences in lattice coordinates
from the zero residue to the coordinate residues have odd determinant.

For \(x,y,z\in X\), the point \(x+y-z\) belongs to \(\theta+L\).
Thus \(2\ip{x-z}{y-z}=|x+y-z|^2-|z|^2\ge0\). By the equality
case of the nonobtuse set theorem of Danzer and Gr\"unbaum
\cite{DG}, \(X\) is the vertex set of a rectangular box.
Its edge vectors at a vertex belong to \(L\). If they generated
a proper sublattice, reduction modulo these edges would give
a nonvertex of \(\theta+L\) in the box. Strict convexity of the
squared norm makes every such point strictly closer to zero,
which is impossible.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rigidity}]
By Lemma~\ref{lem:attain}, take a minimizer \(f\). Suppose equality
holds in the lower bound proved in Section~\ref{sub:twist}.
Choose \(\theta\) with \(\dist(\theta,P^*)=\mu(P^*)\).
Equality in Parseval's bound implies that \(u=u_\theta\) in
\eqref{eq:twist} has a finite expansion supported on the nearest
points of \(\theta+P^*\). Thus \(u\) is analytic,
\(-\Delta u=4\pi^2\mu(P^*)^2u\), and
\(u(x+a)=e^{2\pi i\ip{\theta}{a}}u(x)\) for \(a\in P\).

By \eqref{eq:twist}, almost everywhere
\[
 u(x)=\sum_{a\in P}e^{-2\pi i\ip{\theta}{a}} f(x+a).
\]
For each \(a\in P\), the quotient \(f(x+a)/u(x)\) is locally
\(H^1\) on \(\{u\ne0\}\). By packing it takes only the values
zero and \(e^{2\pi i\ip{\theta}{a}}\) almost everywhere. Its weak
gradient therefore vanishes, so the quotient is constant almost
everywhere on each connected component. Since \(P\) is countable,
all these identities hold simultaneously almost everywhere.
On each component \(C\) exactly one index \(a(C)\) is active.
On \(C+b\) the active index is \(a(C)-b\). Thus the labels
\(\ell|_C=-a(C)\) satisfy Lemma~\ref{lem:order}. There is a
zero of order at least \(n\). Lemma~\ref{lem:shell} shows that
\(P^*\), and hence \(P\), has an orthogonal basis.

Conversely, in orthogonal coordinates write
\(P=\bigoplus_i a_i\Z e_i\), \(a_i>0\). The product of first
Dirichlet eigenfunctions on the intervals \((0,a_i)\), extended by
zero and normalized, has energy
\(\pi^2\sum_i a_i^{-2}=4\pi^2\mu(P^*)^2\).
To see uniqueness, the frequencies at equality are
\(s=(\varepsilon_i/(2a_i))_{i=1}^n\), \(\varepsilon_i\in\{-1,1\}\).
The functions \(\varepsilon\mapsto\prod_{i\in A}\varepsilon_i\)
for \(A\subset\{1,\ldots,n\}\) form an orthogonal basis on the
sign cube. At a zero \(x_0\) of order at least \(n\), the derivative
\(\prod_{i\in A}\partial_i\) vanishes for every proper subset \(A\),
including the empty set. Hence the shifted coefficients
\(c_s e^{2\pi i\ip{s}{x_0}}\) are orthogonal to all but the full-set
character. They are proportional to \(\prod_i\varepsilon_i\).
Equivalently,
\[
 u(x)=C\prod_{i=1}^n\sin\big(\pi(x_i-x_{0,i})/a_i\big).
\]
The open boxes on which \(u\) is nonzero form a single free
\(P\)-orbit. Exactly one has label zero. On that box \(f=|u|\)
almost everywhere, and on all the others \(f=0\) almost everywhere.
Their boundaries form a null set.
\end{proof}

\section{Perimeter under rotation}\label{sec:rotation}

We now prove Theorem~\ref{thm:rot}. Write \(e_1,\ldots,e_n\) for
the fixed coordinate axes and \(v_1,\ldots,v_n\) for an orthonormal
basis adapted to the flag \(V_k\) in \eqref{eq:prefixdet}.
The latter basis moves with the lattice. For a polyhedral tile \(K\)
write
\[
 J_p(K)=D^{-1}\int_{\partial K}\|\nu_K\|_p\,d\HH,\qquad
 \alpha(v)=D^{-1}\int_{\partial K}|\ip{\nu_K}{v}|\,d\HH .
\]

\subsection{Simultaneous slice inequalities}
For a symmetric convex body \(C\) in a subspace, let
\(h_C(x)=\max_{z\in C}\ip{x}{z}\) be its support function on
\(\R^n\). We write \(|C|_k\) for \(k\)-dimensional volume.

\begin{lemma}\label{lem:slices}
For each \(k\in\K\) and each origin-symmetric convex body
\(C\subset V_k\),
\begin{equation}\label{eq:slice}
 D^{-1}\int_{\partial K}h_C(\nu_K)\,d\HH
 \ge k |C|_k^{1/k}\Delta_k(P)^{-1/k}.
\end{equation}
In particular,
\begin{equation}\label{eq:dirprod}
 \prod_{i\le k}\alpha(v_i)\ge\prod_{i\le k}2b_i
 \quad(k\in\K).
\end{equation}
\end{lemma}

\begin{proof}
Almost every slice of \(K\) parallel to \(V_k\) packs by \(P\cap V_k\).
Thus its volume \(w\) is at most \(\Delta_k(P)\).
For \(w>0\), Brunn--Minkowski applied in the slice gives perimeter
with integrand \(h_C\) at least
\[
 k |C|_k^{1/k} w^{1-1/k}
 \ge k |C|_k^{1/k}\Delta_k(P)^{-1/k}w .
\]
Indeed the first variation at zero under addition of \(tC\) is the
sum of the exposed face areas times \(h_C\) on their normals.
For a polyhedral slice the lower-dimensional faces contribute
\(O(t^2)\) when \(k\ge2\). When \(k=1\) count the endpoints of
the nonempty intervals.

Let \(\pi_k\) denote orthogonal projection onto \(V_k\).
On a face with normal \(\nu\), the coarea factor for projection to
\(V_k^\perp\) is \(|\pi_k\nu|\), and the slice normal is
\(\pi_k\nu/|\pi_k\nu|\) when the factor is positive. Their
contribution is therefore \(h_C(\nu)\), including zero when the
factor vanishes. Integrating over the slices proves \eqref{eq:slice}.

All \(\alpha(v_i)\) are positive, as is seen by counting endpoints
of lines through an interior ball. Take \(C\) to be the box in
\(V_k\) with half-widths \(1/\alpha(v_i)\) in the first \(k\)
adapted coordinates. The left side of \eqref{eq:slice} is \(k\).
Use \eqref{eq:prefixdet} to get \eqref{eq:dirprod}.
\end{proof}

Lemma~\ref{lem:prefix} gives, for nonnegative nonincreasing weights
constant on blocks,
\begin{equation}\label{eq:dirweights}
 \sum_i w_i\alpha(v_i)^p\ge2^p\sum_i w_i b_i^p .
\end{equation}
In particular, the integral triangle inequality with \(p=2\) gives
\begin{equation}\label{eq:explicit}
 F(P)/D=2S(P)/D=I_2(P)\ge 2\|b\|_2 .
\end{equation}
For \(p<2\), the directions on the left of \eqref{eq:dirweights}
are adapted to the flag while \(J_p\) uses the fixed axes.

\subsection{Convex sections for all the ranks}
To combine \eqref{eq:slice} across ranks we control widths in both
bases. The fixed axes give the \(\ell_1\) estimate and the adapted
axes the \(\ell_2\) estimate.

\begin{lemma}\label{lem:bodies}
For every flag as above and every choice of the fixed axes,
there are origin-symmetric convex bodies \(C_k\subset V_k\),
\(k\in\K\), with \(|C_k|_k^{1/k}\ge c>0\) and
\begin{equation}\label{eq:width}
 \left(\sum_{k\in\K} d_k
     \left(\frac{h_{C_k}(x)}k\right)^p\right)^{1/p}
 \le 6^{1/p}\|x\|_p
 \qquad(x\in\R^n,\ 1\le p\le2).
\end{equation}
\end{lemma}

\begin{proof}
List both bases as \(g_i=e_i\), \(g_{n+i}=v_i\) for \(1\le i\le n\).
Set \(\omega_k=d_k/k\). Unit slab half-widths would give a sum
\(\sum_k\omega_k\) as large as the harmonic sum. Instead, for
\(1\le j\le2n\) put
\begin{equation}\label{eq:widthchoice}
 a_{kj}=|\pi_k g_j|^{1/3},\qquad
 s_{kj}=\frac16\sum_{\substack{l\in\K\\l\le k}}\omega_l a_{lj},
 \qquad
 t_{kj}=\frac{a_{kj}}{(1+s_{kj})^2}.
\end{equation}
For fixed \(j\) the increments of \(s_{kj}\) are \(\omega_k a_{kj}/6\).
The resulting half-widths \(t_{kj}\) satisfy, by right endpoint sums,
\begin{equation}\label{eq:columns}
 \sum_{k\in\K}\omega_k t_{kj}
 \le6\int_0^\infty(1+s)^{-2}\,ds=6.
\end{equation}
We must check that the reductions in width leave enough volume
at each rank. Since \(\sum_j a_{kj}^6=2k\), Minkowski's inequality
gives
\[
 \|(s_{kj})_j\|_6
 \le\frac{2^{1/6}}6\sum_{\substack{l\in\K\\l\le k}}d_l l^{-5/6}
 \le\frac{2^{1/6}}6\int_0^k r^{-5/6}\,dr=(2k)^{1/6}.
\]
With the widths in \eqref{eq:widthchoice} let
\[
 C_k=\{z\in V_k:|\ip{z}{g_j}|\le t_{kj}\quad(1\le j\le2n)\}.
\]
The adapted axes ensure boundedness. Omit vacuous constraints with
\(a_{kj}=0\). Since \(a_{kj}(1+s_{kj})\le a_{kj}+s_{kj}\),
\[
 \sum_j\left|\frac{\pi_k g_j}{t_{kj}}\right|^3
 =\sum_j a_{kj}^6(1+s_{kj})^6
 \le\big(\|(a_{kj})_j\|_6+\|(s_{kj})_j\|_6\big)^6
 \le128k .
\]
The slab inequality of Ball and Pajor \cite[Theorem~2]{BP}, at
exponent three, says that
\(\{z\in\R^k:|\ip{z}{u_j}|\le1\ \forall j\}\) has volume at least
\(c^k\) whenever \(\sum_j|u_j|^3\le128k\).
This gives the desired volume of \(C_k\).

It remains to exploit \eqref{eq:columns}. Choose any \(z_k\in C_k\)
and form the linear map
\[
 (Ax)_k=k^{-1}\ip{x}{z_k},\qquad k\in\K,
\]
where the target has mass \(d_k\) at \(k\). In the fixed basis,
\eqref{eq:columns} gives
\[
 \sum_k d_k|(Ax)_k|
 \le\sum_{j=1}^n |x_j|\sum_k\omega_k|\ip{z_k}{e_j}|
 \le6\|x\|_1 .
\]
In the adapted basis \(z_k\) has at most \(k\) nonzero coordinates,
each of modulus at most one. Weighted Cauchy--Schwarz gives
\[
 |\ip{x}{z_k}|^2
 \le k\sum_{i\le k}|\ip{z_k}{v_i}|\,|\ip{x}{v_i}|^2 .
\]
Multiply by \(d_k/k^2\) and sum over \(k\). By \eqref{eq:columns}
in the adapted basis,
\[
 \sum_k d_k|(Ax)_k|^2\le6\|x\|_2^2 .
\]
These bounds hold also for the complexified map.
Riesz--Thorin interpolation now gives norm at most \(6^{1/p}\)
from \(\ell_p^n\) to \(\ell_p(\K,(d_k))\).
For any real \(x\), choose each \(z_k\) to realize \(h_{C_k}(x)\).
The uniform operator bound gives~\eqref{eq:width}.
\end{proof}

\subsection{The least cost}
For any orientation, \eqref{eq:slice} and
\(\Delta_k^{-1/k}\ge b_k\) give
\[
 D^{-1}\int_{\partial K}\frac{h_{C_k}(\nu_K)}k\,d\HH
 \ge c b_k .
\]
Take the weighted \(\ell_p\) norm in \(k\) and use the integral
triangle inequality followed by \eqref{eq:width}. We obtain
\[
 c\|b\|_p=c\left(\sum_k d_k b_k^p\right)^{1/p}
 \le 6^{1/p}J_p(K).
\]
This holds for every tile in every orientation.

For the reverse bound choose \(O_-\) sending \(v_i\) to \(e_i\).
If \(f_0\) is the product function in \eqref{eq:budget}, set
\(f=f_0\circ O_-^{-1}\). It is admissible for \(O_-P\).
By \eqref{eq:packing} and \eqref{eq:coarea},
\[
 I_p(O_-P)\le4\left(\int\|\nabla f\|_p^2\right)^{1/2}.
\]
Minkowski's inequality in \(L^{2/p}\), followed by the comparison
of the \(\ell_p\) and \(\ell_2\) norms on each block, yields
\begin{align*}
 \left(\int\|\nabla f\|_p^2\right)^{p/2}
 &\le\sum_{i=1}^n\|\partial_i f\|_{L^2}^p\\
 &\le\sum_{k\in\K}d_k^{1-p/2}
        \left(\int|\operatorname{proj}_{O_-W_k}\nabla f|^2\right)^{p/2}
 \le C^{p/2}\sum_k d_k b_k^p .
\end{align*}
The same \(O_-\) and the same test function work throughout the
interval. The final choice of tile may depend on \(p\).

\subsection{The greatest cost}
Every orientation satisfies
\[
 I_p(OP)\le n^{1/p-1/2} I_2(P)\lesssim n^{1/p-1/2}\|b\|_2.
\]
For the reverse estimate we choose the orientation before considering
any competing tile. Write
\[
 x_i=\frac{n b_i^2}{\|b\|_2^2},\qquad H=\{i:x_i\ge1\}.
\]
Thus \(\sum_i x_i=n\), and \(H\) is an initial union of blocks.

If \(\sum_{i\notin H} x_i\ge n/2\), take \(O_+=O_-\).
For every tile in that orientation, the triangle inequality and
\eqref{eq:dirweights} give
\[
 J_p(K)^p\ge\sum_i\alpha(e_i)^p\ge2^p\sum_i b_i^p
 \ge 2^{p-1}n^{1-p/2}\|b\|_2^p ,
\]
since \(x_i^{p/2}\ge x_i\) off \(H\).

Otherwise assign to each \(i\in H\) a disjoint coordinate group
\(G_i\) of size \(N_i=\lfloor x_i\rfloor\). This is possible since
the sum of the sizes is at most \(n\). Choose \(O_+\) sending
\(v_i\), \(i\in H\), to \(v_i'=\ind_{G_i}/\sqrt{N_i}\), completing
to an orthonormal basis. For any normal \(\nu\), H\"older's
inequality on the groups gives
\[
 \|\nu\|_p^p\ge\sum_{i\in H} N_i^{1-p/2}|\ip{\nu}{v_i'}|^p .
\]
Use the integral triangle inequality and then \eqref{eq:dirweights}
for the rotated flag with weights \(N_i^{1-p/2}\) on \(H\) and zero
elsewhere. These weights are nonincreasing and constant on blocks,
so we obtain
\begin{align*}
 J_p(K)^p
 &\ge \sum_{i\in H}N_i^{1-p/2}\alpha(v_i')^p
 \ge 2^p\sum_{i\in H}N_i^{1-p/2} b_i^p\\
 &\ge 2^{3p/2-2} n^{1-p/2}\|b\|_2^p ,
\end{align*}
using \(N_i\ge x_i/2\) and \(\sum_{i\in H}x_i\ge n/2\).
Both cases give the required bound uniformly in \(p\). Taking
the infimum over \(K\) completes the proof of
Theorem~\ref{thm:rot}.\qed

\section{Consequences and examples}\label{sec:examples}

\begin{corollary}[Convex packing bodies]\label{cor:convex}
If a convex body \(K\) packs by \(P\), then
\[
 \lambda_1^{\rm Dir}(\interior K)\ge4\pi^2\mu(P^*)^2,
\]
with equality precisely when \(K\) is a translate of the box
spanned by an orthogonal basis of \(P\).
\end{corollary}

\begin{proof}
The zero extension of the normalized positive ground state is
admissible in \eqref{eq:lambda} with closed support \(K\).
Apply Theorem~\ref{thm:rigidity}.
\end{proof}

If an origin-symmetric convex body \(V\) meets \(P\setminus\{0\}\)
only on its boundary and at least once, then \(\tfrac12 V\) packs.
Thus the outer bounds \(\mu(P^*)^2\le\lambda_1^{\rm Dir}(\interior V)/\pi^2\)
in \cite[Theorem~2.2]{Go} agree precisely when \(\tfrac12 V\) is
such a box.

\subsection{Several ranks can contribute}
Let \(P\) be rectangular with side lengths \(a_1\le\cdots\le a_n\).
In orthonormal coordinates parallel to the periods, every rank \(k\)
lattice frame has matrix \(\operatorname{diag}(a_i)M\) with \(M\)
integral. Each nonzero \(k\)-row minor has modulus at least
\(\prod_{i\le k}a_i\). By Cauchy--Binet and the example of the first
\(k\) periods, \(\Delta_k(P)=\prod_{i\le k}a_i\). Thus
\[
 \lp(P)=\pi^2\sum_i a_i^{-2},\qquad
 \frac{S(P)}D\asymp\left(\sum_i a_i^{-2}\right)^{1/2}.
\]
For periods parallel to the axes, \(I_1(P)=2\|b\|_1\). Indeed,
\eqref{eq:dirweights} gives \(J_1(K)=\sum_i\alpha(e_i)\ge2\sum_i a_i^{-1}\)
and the coordinate box attains the bound.

For \(a_i=\sqrt i\) the normalized spine area grows as \(\sqrt{\log n}\),
although
\[
 \max_{1\le k\le n}\frac{\sqrt k}{\Delta_k(P)^{1/k}}
 =\max_{1\le k\le n}\frac{\sqrt k}{(k!)^{1/(2k)}}\le\sqrt e.
\]
This is the dual of the covering-radius example in \cite[p.~4]{Da}.
Choosing the best single rank loses information even for boxes.

\subsection{Two integral lattices realizing the extreme orders}
Let \(n=4^m\) and \(P=\sqrt n\,(\Z\oplus n\Z^{n-1})\).
The coordinate box and Theorem~\ref{thm:rot} give
\(I_p(P)\asymp\|b\|_p\asymp n^{-1/2}\) throughout \([1,2]\).
Take the normalized Walsh--Hadamard matrix \(O\) of order \(n\).
Its entries are \(\pm1/\sqrt n\), so \(P,OP\subset\Z^n\).

The shortest coordinate period becomes a vector \(v\) with all
coordinates of modulus one. Each tile \(K\) for \(OP\) is disjoint
from \(K+v\) up to null sets. With \(1/p+1/p'=1\), the translation
estimate used in \eqref{eq:loss} gives
\[
 2D\le\int_{\partial K}|\ip{v}{\nu_K}|\,d\HH
 \le n^{1/p'}D J_p(K).
\]
Together with Theorem~\ref{thm:rot} this gives
\[
 I_p(OP)\asymp n^{1/p-1},\qquad
 \frac{I_p(OP)}{I_p(P)}\asymp n^{1/p-1/2}.
\]
Thus for each fixed \(1\le p<2\) two lattices with identical
determinant data in every rank can have an arbitrarily large cost ratio.

\end{document}